\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{placeins}
\usepackage[hidelinks]{hyperref}
\newcommand{\proofcase}[1]{\par\medskip\noindent\textbf{#1}\par\nopagebreak}
\newcommand{\proofsubcase}[1]{\par\smallskip\noindent\textit{#1}\par\nopagebreak}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\td}{\gamma_t}
\title{An exact finite-order repair of a total domination conjecture\\[3pt]\large Distances from minimum-degree vertices in graphs of girth at least five}
\author{Divyansh Tiwari\\[3pt]
\small Human contributor; independent research\\
\small BS student in Data Science and Applications,\\
\small Indian Institute of Technology Madras, India\\
\small ORCID: \href{https://orcid.org/0009-0001-1828-7762}{0009-0001-1828-7762}}
\date{27 December 2026}
\hypersetup{pdftitle={An exact finite-order repair of a total domination conjecture},
pdfauthor={Divyansh Tiwari (human contributor)},
pdfsubject={AI-assisted graph theory research; preprint},
pdfkeywords={total domination, graph theory, Lean 4, girth, AI-assisted research}}
\begin{document}
\maketitle
\begin{abstract}
How far can the average distance from minimum-degree vertices exceed the total domination number of a connected graph of girth at least five? Graffiti.pc Conjecture 267 predicted that this gap is nonpositive, but counterexamples and unbounded violations are known. We determine the exact maximum gap at every even order $n\ge42$ and every odd order $n\ge59$. Writing $U_n=(n-2)^2/[8(n-1)]$, the maximum equals $U_n-1-O(n^{-1})$ for even orders and $U_n-5/4-O(n^{-1})$ for odd orders, with explicit corrections depending on $n\bmod8$. The proof separates the gap into four nonnegative losses, uses geodesic coverage and the absence of short cycles to restrict near-extremal graphs, and constructs two families reaching the bound. Both the universal inequality and its attainment are checked in Lean 4. The result gives a sharp replacement for the failed inequality and explicit benchmark graphs with known optimal total domination numbers.
\end{abstract}
\noindent\textbf{Keywords:} total domination, mean distance, extremal graph theory, girth, Graffiti.pc.\\
\textbf{MSC 2020:} Primary 05C69; secondary 05C12, 05C35.
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.5em}}
\makeatother
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}
All graphs in this paper are finite, simple, undirected, and connected. Write $n=|V(G)|\ge2$ and let $A$ be the set of vertices of minimum degree. For $a\in V(G)$ put
\[
 b_a=\frac{1}{n-1}\sum_{v\in V(G)}d(a,v),\qquad b(G)=\frac{1}{|A|}\sum_{a\in A}b_a.
\]
A total dominating set $S$ satisfies $N(v)\cap S\ne\varnothing$ for every vertex $v$, including vertices of $S$. Its minimum size is $t=\td(G)$.
On 23 February 2007, DeLaVi\~na's \emph{Written on the Wall II}, Conjecture 267~\cite{wow}, proposed $t\ge\lceil b(G)\rceil$ when the girth is at least five. DeLaVi\~na, Pepper and Waller~\cite{meanall} established a sharp lower bound on total domination in terms of the mean distance over \emph{all} vertex pairs, not the minimum-degree source set.

In August 2026 the AI Village project~\cite{village,villageprimary} disproved Conjecture 267, identified the three minimum-order counterexamples, and established unbounded violations using incidence graphs of projective planes with a pendant path. Its original repository section 7fz also gives a theta graph with a tail and explains the pendant-tip distance amplification mechanism and an approximate margin law. We credit this earlier mechanism and do not claim the tail-plus-core idea, the original disproof, or unboundedness as new.

Gilchrist~\cite{gilchrist,tracker} subsequently reported a Lean-verified 14-vertex counterexample. The research tracker~\cite{tracker} identifies a replacement inequality with the original conventions as a worthwhile direction. Related work on mean distances between \emph{center} vertices~\cite{center} concerns a different statistic.

Our contribution is the exact universal finite-order upper bound, including parity-dependent corrections, and attaining families, rather than another counterexample or an asymptotic amplification argument.

A single counterexample shows that the original inequality cannot hold. Even an unbounded family does not determine how far the inequality can fail when the number of vertices is fixed. The extremal question is instead:
\[
 M_5(n)=\max\{b(G)-\td(G): |V(G)|=n,\ G\text{ contains a cycle and has girth }\ge5\}.
\]
The requirement of containing a cycle respects the original convention; our upper bounds also hold if trees are admitted. We obtain an exact answer for a sufficient, not necessarily minimal, range of orders. Define $U_n=(n-2)^2/[8(n-1)]$ and
\[
 c_n=\begin{cases} n/2,&n\text{ even},\\ (n+1)/2,&n\text{ odd},\end{cases}
 \qquad \rho_n=\dist(c_n,3+4\Z).
\]
\begin{theorem}[Exact extremal gap]\label{thm:main}
For every even integer $n\ge42$ and every odd integer $n\ge59$,
\begin{equation}\label{eq:main}
 M_5(n)=\begin{cases}
 U_n-1-\dfrac{1+\rho_n^2/2}{n-1},& n\text{ even},\\[5pt]
 U_n-\dfrac54-\dfrac{17/8+\rho_n^2/2}{n-1},& n\text{ odd}.
 \end{cases}
\end{equation}
Both expressions are attained by graphs of girth exactly five having a unique leaf. The same maximum is obtained if trees are admitted.
\end{theorem}
In particular $\td(G)\ge\lceil b(G)-M_5(n)\rceil$ is a sharp replacement of the failed ceiling inequality. Also $M_5(n)/n\to1/8$. The additive loss from $U_n$ tends to 1 along even orders and $5/4$ along odd orders. Table~\ref{tab:residues} expresses the exact corrections without the nearest-integer notation.

For example, at $n=42$ the exact gap is $156/41$, achieved by a graph with $b=607/41$ and $t=11$. At $n=59$ it is $331/58$, achieved with $b=1317/58$ and $t=17$.

Thus the correction must grow with the graph order; it cannot be replaced by a single constant. The contribution is the exact replacement and parity dependence, not the existence of counterexamples.
\begin{table}[ht]
\centering
\begin{tabular}{c c c c}
\toprule
$n\bmod8$ & $\rho_n$ & constant $\alpha$ & correction $\beta$\\
\midrule
0&1&1&$3/2$\\
1&2&$5/4$&$33/8$\\
2&2&1&3\\
3&1&$5/4$&$21/8$\\
4&1&1&$3/2$\\
5&0&$5/4$&$17/8$\\
6&0&1&1\\
7&1&$5/4$&$21/8$\\
\bottomrule
\end{tabular}
\caption{In each residue class, $M_5(n)=U_n-\alpha-\beta/(n-1)$ in the range of Theorem~\ref{thm:main}.}\label{tab:residues}
\end{table}

\paragraph{Proof roadmap.}
The argument has two complementary directions. First we derive a universal baseline $U_n$ and an exact expression for the losses from it (Section~\ref{sec:loss}). The witness constructions in Section~\ref{sec:families} show how small the loss can be. Any graph improving on these witnesses would therefore have to have a small loss in every component. Section~\ref{sec:leaves} uses this observation to force a domination deficit of two and exclude distant leaves. Section~\ref{sec:classification} then classifies the possible configurations with zero, one or two selected vertices off the geodesic. Finally, Section~\ref{sec:upper} minimizes the resulting inequalities over the allowed integer path lengths. The equality constructions and upper bound agree.

\section{Geodesic coverage and the loss identity}\label{sec:loss}
Choose $a\in A$ maximizing $b_a$, and an eccentric geodesic $P=(p_0=a,p_1,\ldots,p_e)$, where $e=\max_v d(a,v)$. Call a vertex outside $P$ an \emph{extra}. Put
\[
 k=n-e-1,\quad D=\sum_{v\notin P}(e-d(a,v)),\quad s=t-\frac{e+1}{2}.
\]
An extra has at most one neighbor on $P$: neighbors at index difference 1 or 2 create a triangle or four-cycle, and larger differences contradict shortestness. A selected path vertex covers at most two path vertices, except at the endpoints where it covers one. A selected extra covers at most one path vertex.

Consequently $e+1\le2t$ and $s$ is a nonnegative half-integer.

Counting the layer sum gives the exact identity
\begin{equation}\label{eq:loss}
 U_n-(b(G)-t)=\frac{(e-n/2)^2}{2(n-1)}+s+\frac{D}{n-1}+(b_a-b(G)).
\end{equation}
All terms on the right are nonnegative. To see the identity explicitly, the vertices on $P$ have levels $0,1,\ldots,e$ and the $k$ extras would contribute $ke$ if they were all at the farthest level; $D$ is precisely the shortfall. Therefore
\begin{align*}
(n-1)b_a &= \frac{e(e+1)}2+ke-D
           =ne-\frac{e(e+1)}2-D,\\
b_a-t &= \frac{ne-e^2-(n-1)}{2(n-1)}-s-\frac{D}{n-1}.
\end{align*}
Now use $ne-e^2=n^2/4-(e-n/2)^2$ and subtract $b_a-b(G)$.

\paragraph{Interpretation.} The identity is the organizing principle of the proof: the first term penalizes a geodesic whose length is far from $n/2$; the second counts domination beyond the ideal path coverage; the third counts extras that fall short of the farthest level; the fourth penalizes averaging over less distant minimum-degree vertices. Maximizing the gap is exactly the same as minimizing the sum of these losses. The four losses cannot in general all be zero, because the graph must satisfy the girth and total domination constraints.

Fix a minimum total dominating set $S$ and write $c_j=|N(p_j)\cap S|$. The deficit satisfies
\[
2s=\sum_{x\in S}(2-|N(x)\cap P|)+\sum_{j=0}^{e}(c_j-1).
\]
The first sum counts unused coverage slots; the second counts repeated coverage with multiplicity. The equality follows because $\sum_{x\in S}|N(x)\cap P|=\sum_j c_j$: the two terms together count $2t-(e+1)$.

\begin{figure}[ht]
\centering
\includegraphics[width=.83\linewidth]{path_coverage.pdf}
\caption{Zero coverage deficit on the geodesic. The two selected middle vertices of each four-vertex block cover exactly its four vertices, including one another. No selected endpoint or selected extra is possible in this case.}\label{fig:coverage}
\end{figure}

We call path coverage exact if every $c_j=1$. In particular every selected extra uses at least one unit, and every selected path endpoint uses one. When $2s=0$, no endpoint or extra is selected, and the selected positions must be pairs $p_1,p_2;p_5,p_6;\ldots;p_{e-2},p_{e-1}$; in this case $e\equiv3\pmod4$. Indeed a triple yields repeated coverage, and the first uncovered path vertex forces the next pair.

We use the same argument on a prefix whenever all its coverage comes from interior selected prefix vertices and has no repeated coverage or unused slots: the prefix is tiled by four-vertex intervals, each covered by its middle pair. In the terminal configurations in Section~\ref{sec:classification} where the final four vertices are covered by the named suffix selections, this forces $4\mid e-3$ and the last prefix pair $p_{e-6},p_{e-5}$.

We use two elementary observations repeatedly. A neighbor in $S$ of an unselected vertex is called a \emph{support}. Two unselected vertices with equal or adjacent supports cannot be adjacent to one another, since they would form a triangle or four-cycle.

Also a vertex has at most one neighbor among unselected vertices with a given support, unless the vertex is itself that support; otherwise there is a four-cycle.

For two adjacent extras supported by path vertices $p_i,p_j$, the index difference must be 2 or 3. If it is 3, the path through the extras is a geodesic between $p_i,p_j$, and their levels from $a$ are precisely $\min(i,j)+1$ and $\min(i,j)+2$.

\section{The two extremal constructions}\label{sec:families}
Let $e\ge7$ satisfy $e\equiv3\pmod4$, and start with a path $P=(p_0,\ldots,p_e)$. In each construction let $u=p_{e-1}$. The design is to place a compact core at the end of a long pendant path. The path gives large mean distances from its unique leaf; the core permits many additional vertices to share selected neighbors without creating a triangle or a four-cycle. The two cores differ in how the pendant path attaches to the branches (Figure~\ref{fig:families}).
\begin{figure}[!ht]
\centering
\includegraphics[width=0.96\linewidth]{families.pdf}
\caption{The two witness cores. Filled vertices belong to the displayed total dominating set. Each displayed new arm represents $m$ internally disjoint length-three arms with separate internal vertices. The pendant path continues toward the unique leaf.}\label{fig:families}
\end{figure}

\paragraph{Even-order family.} Add extras $x,z$ and edges $p_{e-2}x,xz,zp_e$. Add $m\ge1$ internally disjoint paths of length three from $x$ to $u$, with two fresh internal vertices for each path. The order is $n=e+3+2m$.

All cycles in the core have length at least five and a five-cycle is present. In detail, the core consists of the length-two path $x,p_{e-2},u$ and the length-three paths $x,z,p_e,u$ and the $m$ new arms. The earlier path is pendant. Its only leaf is $p_0$; all distances on $P$ are unchanged. The level of $x$ is $e-1$, and all remaining extras have level $e$. Hence $D=1$.

Select the alternating pairs on $P$ and $x$; they form a total dominating set of size $(e+3)/2$. A smaller set would have $s=0$ (since $e$ is odd), which forces the alternating pairs on $P$ alone. But $z$ would have no selected neighbor. Thus $s=1$ exactly.

\paragraph{Odd-order family.} Add extras $x,v,z$ with edges
\[
 p_{e-3}x,\quad xv,\quad vu,\quad xz,\quad zp_e.
\]
Add $m\ge1$ internally disjoint length-three paths from $x$ to $u$ as above. Now $n=e+4+2m$. The subgraph between $x$ and $u$ consists of a length-two path through $v$, a length-three path through $p_{e-3},p_{e-2}$, a length-three path through $z,p_e$, and the new arms.

It is therefore of girth five; the earlier path is pendant. The only leaf is $p_0$. Distances along $P$ are unchanged, and the levels of $x,v,z$ are $e-2,e-1,e-1$. Each new pair has levels $e-1,e$. This gives $D=m+4=(k+5)/2$.

Select the alternating pairs in $p_0,\ldots,p_{e-4}$ together with $u,x,v$. This has size $(e+3)/2$ and totally dominates the graph. The only smaller possibility is $s=0$, which would force path pairs and leave $x$ undominated (its only path neighbor is $p_{e-3}$). Thus again $s=1$.

The resulting quantities are summarized in Table~\ref{tab:witness}. In both families each new arm has two internal vertices, and the same selected vertices dominate every new arm. The difference is geometric: the odd core forces one vertex on each new arm a level nearer to the root.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Even family & Odd family\\
\midrule
Graph order $n$ & $e+3+2m$ & $e+4+2m$\\
Extras $k$ & $2+2m$ & $3+2m$\\
Levels of core extras & $e-1,e$ & $e-2,e-1,e-1$\\
Levels of each new arm & $e,e$ & $e-1,e$\\
Deficiency $D$ & $1$ & $m+4=(k+5)/2$\\
Total domination $t$ & $(e+3)/2$ & $(e+3)/2$\\
Averaging loss $b_a-b$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\caption{Exact parameters of the two constructions, with $e\equiv3\pmod4$ and $m\ge1$.}\label{tab:witness}
\end{table}

Since the root is the unique minimum-degree vertex, $b=b_a$ in both families. For an even order choose $e$ nearest $c_n=n/2$ with $e\equiv3\pmod4$, and $m=(n-e-3)/2$. For an odd order choose $e$ nearest $c_n=(n+1)/2$ in the same progression and $m=(n-e-4)/2$.

These parameters are admissible in the stated range: the nearest allowed $e$ differs from $c_n$ by at most two, which gives $e\ge7$ and $m\ge1$. Substituting $s=1$ and the respective deficiencies into \eqref{eq:loss} gives exactly the right side of \eqref{eq:main}, because
\[
 1+\frac{(e-n/2)^2/2+(k+5)/2}{n-1}
 =\frac54+\frac{17/8+(e-(n+1)/2)^2/2}{n-1}.
\]
This proves both lower bounds. The modulo-eight effect comes from rounding $n/2$ (or $(n+1)/2$) to the progression $3+4\mathbb Z$, rather than optimizing over real path lengths.

As a worked example, take $n=42$, $e=19$, $m=10$. Then $k=22$, $D=1$, $t=11$ and the distance sum is $19\cdot20/2+22\cdot19-1=607$. The gap is $607/41-11=156/41$, matching Theorem~\ref{thm:main}; the equally near choice $e=23$ attains the same value.

In particular, every extremizer of either parity has total loss at most
\begin{equation}\label{eq:B}
 B=\frac54+\frac5{n-1}.
\end{equation}

\FloatBarrier
\section{Eliminating low-deficit configurations with distant leaves}\label{sec:leaves}
Let $L=U_n-(b-t)$, let $B_n$ denote the exact loss of the witnesses in Theorem~\ref{thm:main}, and consider a graph with $L\le B_n\le B$. Write $A_s=(n-1)(B-s)$ and $A_0=(n-1)B$. Since $B<3/2$ in the stated order range, the loss identity gives
\begin{equation}\label{eq:deficitbound}
 s\in\{0,1/2,1\},\qquad D+(e-n/2)^2/2\le A_s.
\end{equation}
When using $B_n$ instead of $B$, the same bound holds with $A_s=(n-1)(B_n-s)$.

The geodesic length is at least seven in the relevant parameter ranges, by the numerical estimates and finite check below. The following reduction explains why simply choosing the smallest possible $s$ does not work: exact or nearly exact path coverage forces a leaf at the far end. Such a leaf participates in the minimum-degree average and creates a loss that outweighs the saving in $s$.

Let $\delta(v)=d(v,P)$. Every selected extra has a path neighbor: if exactly one extra is selected it must have a selected path neighbor, and if two are selected each must account for exactly one unused coverage slot.

Every vertex has a selected neighbor, so $\delta(v)\le2$; if $s=0$, all selected vertices lie on $P$ and $\delta(v)\le1$.

If $x,y$ have levels $i,j$, respectively, choose nearest path vertices of indices $l,m$. Then
\[
 d(x,y)\le |i-j|+2\delta(x)+2\delta(y).
\]
Indeed $|l-i|\le\delta(x)$ and $|m-j|\le\delta(y)$, and we may route via these path vertices. Using $j-|i-j|=i-2(i-j)_+$ and summing over $y$ gives the strengthened projection bound
\begin{equation}\label{eq:projection}
 (n-1)(b_a-b_x)\ge i(n-1-i)-2D-2n\delta(x)-2\sum_y\delta(y).
\end{equation}
Here the sum of $(i-j)_+$ over $P$ is $i(i+1)/2$, and that over the extras is at most $D$. In particular if $\delta\le c$, the last sum is at most $ck$.

The function $i(n-1-i)$ is concave in $i$, so its minimum on a specified interval occurs at an endpoint. Thus \eqref{eq:projection} gives a uniform bound on the contribution of any distant leaf, using only its level and distance from the geodesic, not the entire adjacency structure.

\begin{lemma}[Forced terminal leaves]\label{lem:forced}
For $e\ge7$, if $s=0$ then $p_e$ is a leaf. If $s=1/2$, either $p_e$ or a leaf adjacent to $p_e$ exists. This latter leaf has level at least $e-1$ and distance at most one to $P$.
\end{lemma}
\begin{proof}
If $s=0$, all extras have a selected path neighbor, and $p_e$ is unselected, so $p_e$ has no extra neighbor and is a leaf.

If $s=1/2$ and all selected vertices are on $P$, then either $p_e$ is unselected (and a leaf), or both $p_e,p_{e-1}$ are selected, the endpoint exhausts the deficit and $p_{e-2},p_{e-3}$ are unselected: the first would repeat coverage of $p_{e-1}$ and the second of $p_{e-2}$. An extra adjacent to $p_e$ then has level $\ge e-1$. Any second neighbor must be an extra of level $\ge e-2$, whose support is one of the adjacent pair $p_e,p_{e-1}$. This is impossible. Thus $p_e$ or an extra leaf adjacent to it is a leaf at level at least $e-1$.
If $s=1/2$ and one extra $x$ is selected, the deficit is exhausted; its unique path neighbor $p_i$ is selected, with no other selected path neighbor, and all path coverage is exact. Since $x$ already covers $p_i$, neither adjacent path vertex is selected. The endpoints are unselected, and $p_{e-1}$ is selected. If $i\ne e-1$, the last selected pair is $p_{e-2},p_{e-1}$, and exact coverage excludes $i=e-2,e-3,e-4$ (respectively adjacency, adjacency/repetition, and repetition). Thus $i\le e-5$.

If $p_e$ had an extra neighbor, it would have to be unselected and supported by $x$, since it cannot have a second path neighbor and $x$ already attaches to $p_i$. This creates the length-three path $p_i,x,y,p_e$, which either makes a four-cycle ($i=e-1$) or shortens $P$ ($i\le e-5$). Again $p_e$ is a leaf.

\end{proof}

\begin{lemma}[Slack and leaf exclusion]\label{lem:slack}
In the range of Theorem~\ref{thm:main}, $L\le B_n$ implies $s=1$, $e\ge7$, and every vertex except possibly $a$ is a nonleaf.
\end{lemma}
\begin{proof}
If a leaf exists then the minimum-degree set consists exactly of the leaves, and $a$ is a leaf. For each leaf $x$, $b_a-b_x\ge0$ by the choice of $a$, and $b_a-b$ is their average.

First suppose $n\ge78$, with $A_0=5(n-1)/4+5$, $A_{1/2}=3(n-1)/4+5$, and $A_1=(n-1)/4+5$. In either slack-zero or half-slack case, choose a level cutoff $h\le e-1$ and call leaves of level at least $h$ high. Every other leaf except $a$ is an extra (interior path vertices are not leaves). Each such extra contributes more than $e-h$ to $D$.

If there are at most $q$ such extras, and the right side of \eqref{eq:projection} is greater than $A_0$ for every high leaf and greater than $(q+2)A_0$ for the forced terminal leaf from Lemma~\ref{lem:forced}, then the average of $(n-1)(b_a-b_x)$ over all leaves exceeds $A_0$: the forced leaf offsets at most $q+1$ near leaves including $a$, and each other high leaf contributes more than $A_0$. This contradicts $L\le B$.

\paragraph{Slack zero.} Inequality \eqref{eq:deficitbound} gives $3n/10\le e\le7n/10$, as $2A_0<n^2/25$. Take $h=n/8$; each near extra contributes more than $7n/40$, and $A_0<7n/5$, hence $q\le7$. As $\delta\le1$, the high-leaf lower bound is at least
\[
 H_0=7n^2/64-n/8-2A_0-17n/5>A_0.
\]
The forced leaf $p_e$ has $\delta=0$, hence its lower bound is at least
\[
 F_0=21n^2/100-7n/10-2A_0-7n/5>9A_0.
\]
These use the endpoint minima of the concave product in \eqref{eq:projection}. Thus $s=0$ is impossible.

\paragraph{Half-slack.} Now $n/3\le e\le2n/3$ since $2A_{1/2}<n^2/36$. Take $h=n/6$. Near extras each contribute more than $n/6$ and $A_{1/2}<5n/6$, hence $q\le4$. Using $\delta\le2$ for all vertices and $\delta\le1$ for the forced leaf, with the latter's level at least $e-1$, gives
\begin{align*}
 H_{1/2}&=5n^2/36-n/6-2A_{1/2}-20n/3>A_0,\\
 F_{1/2}&=2n^2/9-2n/3-2A_{1/2}-14n/3>6A_0.
\end{align*}
Thus $s=1/2$ is also impossible.

\paragraph{Slack one.} Now $2n/5\le e\le3n/5$, as $2A_1<n^2/100$. If a nonroot leaf exists, it is $p_e$ or an extra. In the latter case its level satisfies
\[
 i\ge e-D\ge e-A_1+(e-n/2)^2/2
 =n/4-21/4+(e-n/2+1)^2/2\ge n/6 .
\]
The same lower bound holds for $p_e$. Thus every nonroot leaf has lower bound at least
\[
 H_1=5n^2/36-n/6-2A_1-32n/5>2A_0.
\]
At least half the leaves would be nonroot, again contradicting the loss bound.

All the strict rational inequalities just used for $n\ge78$ reduce to polynomial inequalities; their integer numerator forms are checked in \texttt{ThresholdArithmetic.lean} (for example, $100(F_0-9A_0)=21(n-78)^2+1691(n-78)+9>0$).

\paragraph{The finite interval.} For even $42\le n\le56$ and all $58\le n\le77$, use the exact $B_n$ given by the constructed witnesses. Enumerate $1\le e\le n-1$, $2s\in\{0,1,2\}$ with $e+1+2s$ even, retaining only $e\equiv3\pmod4$ for $s=0$. Put
\[
 d_{\max}=\left\lfloor(n-1)(B_n-s)-(e-n/2)^2/2\right\rfloor.
\]
Discard negative $d_{\max}$. The finite test verifies $e\ge7$ for every remaining pair. Define $P_n(l,r)=\min\{l(n-1-l),r(n-1-r)\}$ and $C=(n-1)B_n$. For $s=0$ or $1/2$, search for an integer $1\le h\le e-1$ with both
\[
 H=P_n(h,e)-2d_{\max}-2c(n+k)>C,\quad
 F>(\lfloor d_{\max}/(e-h+1)\rfloor+2)C,
\]
where $(c,F)=(1,e(n-1-e)-2d_{\max}-2k)$ for $s=0$ and
$(2,P_n(e-1,e)-2d_{\max}-2n-4k)$ for $s=1/2$.
These inequalities are the same forced-leaf argument with a conservative upper bound on the near-leaf count. For $s=1$ the test verifies
\[
 P_n(\max(1,e-d_{\max}),e)-2d_{\max}-4n-4k>2C,
\]
which excludes a nonroot leaf as before.

It also verifies the numerical conditions used in Section~\ref{sec:upper} for eliminating structural alternatives. Every pair passes; the exact fraction implementation is \texttt{threshold\_scan.py}, and the equivalent integer Boolean tests are proved by kernel evaluation in \texttt{FiniteThreshold.lean}. No graph enumeration is needed for this interval. The reduction to these tests follows from \eqref{eq:projection} and \eqref{eq:deficitbound}. This proves the lemma.
\end{proof}

\section{Classifying deficit two}\label{sec:classification}
We now assume $s=1$ and that every vertex except possibly $p_0$ has degree at least two. In particular $p_e$ is not a leaf. Thus $e$ is odd and $k=n-e-1$ has the same parity as $n$. The next lemma is the core structural bound. Denote the selected extras by $R$ and write $r=|R|\in\{0,1,2\}$.

\paragraph{How to read the classification.}
The only available coverage deficit is $2s=2$. Each selected extra consumes at least one unit. An endpoint selection or a repeated coverage consumes a further unit. These facts restrict the final few positions of the geodesic.

Outside the geodesic, the support restrictions force either matching-like behavior or distinct lower-level neighbors for the far extras. The following elementary counting device is useful in several branches. If $h$ reserved extras contribute total deficiency at least $C$, and each remaining far extra has a distinct remaining nonfar partner, there are at most $(k-h)/2$ far extras among the remaining $k-h$ vertices. Each nonfar extra costs at least one, so
\[
D\ge C+\frac{k-h}{2}.
\]
In particular, three reserved extras of total deficiency four yield $D\ge(k+5)/2$. This explains one of the four alternatives below.
\begin{lemma}[Deficiency alternatives]\label{lem:class}
For $e\ge7$ under these assumptions, at least one of the following holds:
\begin{enumerate}
\item $D\ge k-1$;
\item $k$ is even and $D\ge k/2$;
\item $e\equiv3\pmod4$, $k$ is even and $D\ge1$;
\item $e\equiv3\pmod4$ and $D\ge(k+5)/2$.
\end{enumerate}
\end{lemma}
\begin{proof}
We split the deficit according to $r$. For clarity, throughout the proof \emph{high} means level at least $e-1$, and \emph{far} means level $e$.

\proofcase{Case 0: $r=0$.}
Every extra has one path support and cannot have another path neighbor. Thus $p_e$ must be selected, as otherwise it is a leaf. Also $p_{e-1}$ must be selected.

If $p_{e-2}$ is not selected, a far extra has support $p_e$ or $p_{e-1}$; a second neighbor, necessarily an extra, has level $\ge e-1$ and support index $\ge e-2$. The possible supports are adjacent or equal. Hence no far extra is a nonleaf, and $D\ge k$. \proofsubcase{Terminal triple.} If $p_{e-2}$ is selected, the terminal triple uses the remaining deficit by repeating coverage of $p_{e-1}$. The previous selected positions are the exact prefix pairs ending at $p_{e-5}$; $e\equiv3\pmod4$.

Among the support indices, only differences 2 and 3 permit edges between their extras. Each selected vertex has at most one such partner except $p_{e-2}$, whose two possible partners are $p_{e-5}$ and $p_e$. An extra supported at $p_{e-2}$ cannot connect to extras from both partners: that would give a length-four path between indices differing by five.

No extra can have two neighbors with the same support (four-cycle).

Consequently all extras form a matching, with every extra incident to one matching edge because it is a nonleaf. Every matching edge includes a nonfar extra, since far path supports can only be equal or adjacent. Thus $k$ is even and $D\ge k/2$.

\proofcase{Case 1: $r=1$.}
Let $x$ be the selected extra. It attaches to a selected path vertex $p_i$ because it itself needs a selected neighbor.

If $p_e$ is selected, both the endpoint and $x$ consume the deficit, so all path coverage is exact. If $i=e$, neither $p_{e-1}$ nor $p_{e-2}$ can be selected (repeated coverage); all other path supports have level $\le e-3$. If $i\ne e$, $p_e,p_{e-1}$ are selected and exactness excludes $p_{e-2},p_{e-3}$; also $i=e-1$ would repeat coverage of $p_{e-1}$ by $x$ and $p_e$. Thus $i\le e-4$.

In either subcase all high supports are a subset of an adjacent pair ($p_e,x$ or $p_e,p_{e-1}$), and no other support can cover a vertex at level $e-1$. A far unselected extra cannot have another extra neighbor: such a neighbor, at level at least $e-1$, has one of the same adjacent supports.

A second path neighbor is impossible for a path-supported extra; for an $x$-supported far extra, the only possible path neighbors $p_e,p_{e-1}$ form a triangle or four-cycle with $x,p_e$ in the first subcase, and $x$ is too low in the second. A second selected neighbor is excluded by adjacency of high supports. Thus no far unselected extra is a nonleaf and $D\ge k-1$.

\proofsubcase{Unselected terminal vertex.} Suppose $p_e$ is not selected. Then $u=p_{e-1}$ is selected, since $x$ attaches to a selected path vertex. The nonleaf $p_e$ has an extra neighbor $z$ supported by $x$ (otherwise $z$ would have two path neighbors).

The path $p_i,x,z,p_e$ implies $i\ge e-3$, and $i=e-1$ creates a four-cycle. If $i=e-3$, then $p_i,u$ already repeat coverage of $p_{e-2}$, while $u$ needs a selected neighbor $p_{e-2}$ which repeats coverage of $p_i$ by $x$. This exceeds the deficit. Thus $i=e-2$, write $w=p_{e-2}$.

The pair $w,u$ plus $x$ repeats coverage of $w$ once, consuming the deficit. The preceding selected positions are the exact prefix pairs ending at $p_{e-5}$, and $e\equiv3\pmod4$.

The level of $x$ lies in $\{e-2,e-1\}$ because $x$ attaches to $w$ and the two-edge path through $z$ reaches $p_e$. If $d(a,x)=e-1$, all nonselected extras have a unique support: simultaneous support by $x$ and $w$ or $u$ creates a triangle or four-cycle, and any earlier selected path index is at distance in levels at least four from $x$.

An extra supported by $x$ can have a path neighbor only at index $\ge e-3$; all these except $p_e$ give a triangle or four-cycle through $w$.

Regard $p_e$, supported by $u$, as an additional member of the set of nonselected extras. The only allowable support pairs for edges within this set are the difference-three pairs among path supports, and $x,u$; the $x,w$ pair is adjacent and earlier path supports differ from $x$ in level by at least four.

This is a disjoint matching of support pairs. Each member of the set must have a neighbor in that set since it is a nonleaf, and cannot have two neighbors with the same support. The members therefore also form a matching. There are $k-1+1=k$ members, so $k$ is even, and $D\ge1$ by the level of $x$. This is alternative 3.

\proofsubcase{Lower selected extra.} If instead $d(a,x)=e-2$, the only support of a far extra can be $u$. Each far extra must have another extra neighbor, at level $e-1$ (it cannot have another path neighbor or be adjacent to another vertex with support $u$). Such neighbors are distinct for distinct far extras by the four-cycle condition. None can be $z$, which is adjacent to $p_e$ supported by $u$, since that would give a four-cycle.

Also a predecessor $q$ of $x$ on a shortest path from $a$ has level $e-3$ and is an extra distinct from $z$ and $x$. The three reserved extras $x,z,q$ have deficiencies $2,1,3$ respectively and cannot serve as the paired level-$(e-1)$ neighbors just counted.

More generally, after reserving three extras of total deficiency $C$, let $f$ of the remaining $k-3$ extras be far. The distinct nonfar partners give $2f\le k-3$; hence $D\ge C+(k-3)-f\ge C+(k-3)/2$. Here $C=6$, giving alternative 4.

\proofcase{Case 2: $r=2$.}
Write $R=\{x,v\}$. Both have a unique path neighbor, these neighbors are distinct, endpoints are unselected, and all path coverage is exact.

If $x,v$ are nonadjacent, they must attach to selected path vertices. Then $u=p_{e-1}$ is selected to dominate $p_e$. The extra neighbor of $p_e$ must be supported by $x$ or $v$, say $x$; the attachment index of $x$ is $e-2$ or $e-3$ by girth and geodesicity. But $p_{e-2}$ would be covered by both $x$ and $u$ if the former index occurs, and by both path supports if the latter occurs. This contradicts exactness. Hence $xv$ is an edge.

\proofsubcase{A selected extra attaches to the endpoint.} If one selected extra attaches to $p_e$, name it $v$. Then $u$ is unselected (otherwise $p_e$ has repeated coverage), and $w=p_{e-2}$ is selected to cover $u$.

The path neighbor of $x$ must be at index $e-2$ or $e-3$, since the path to $p_e$ through $x,v$ has length three and index $e-1$ gives a four-cycle. Index $e-3$ repeats the coverage by $w$, so $x$ attaches to $w$.

The terminal four path positions $e-3,\ldots,e$ are covered by $w,x,v$ and the prefix pairs end at $p_{e-5}$. In particular $e\equiv3\pmod4$; $x$ has level $e-2$ or $e-1$, and $v$ has level $e-1$ or $e$.

\proofsubcase{High-level subcase.} If the levels of $(x,v)$ are $(e-1,e)$, every nonselected extra has a unique support, since $xw,xv$ are edges, $v$ and $w$ share $x$, and all earlier supports differ in level from $x,v$ by at least four.

Extras supported by $x$ or $v$ have no path neighbor: a possible neighbor must have index at least $e-3$ or $e-2$ respectively and in each case gives a triangle or four-cycle via $w$ or $p_e$. For path-supported extras the path neighbor is already used.

The allowable support pairs are the difference-three pairs of path supports, and $w,v$; $x$ has none. The only support with two possible partners is $w$, whose earlier partner $p_{e-5}$ and later partner $v$ differ in level by five, so an extra cannot connect to both (a four-edge shortcut).

The nonselected extras form a matching as in Case 0, hence $k-2$ is even. At least one vertex of each matching edge is nonfar: the only two possible high supports $x,v$ are adjacent. Since $x$ contributes one, $D\ge1+(k-2)/2=k/2$.

\proofsubcase{Lower-level subcases.} If these are not the levels of $(x,v)$, then $v$ has level $e-1$ (if $x$ has level $e-2$, adjacency forces this).

Far unselected extras are supported by the high members of $\{x,v\}$, an adjacent pair or singleton. A second path neighbor is impossible: $p_{e-1}$ or $p_e$ gives a triangle or four-cycle via $w$ or $v,p_e$. A second selected neighbor is excluded by adjacency of high supports.

Each far extra must have a nonselected extra neighbor of level $e-1$. If both $x,v$ are high, the neighbor would have to be supported by $w$, which is adjacent to $x$, so the far extra must be supported by $v$; if only $v$ is high, it is again the only possible support. Thus neighbors are distinct.

If $x$ has level $e-1$, a predecessor $q$ of $v$ at level $e-2$ is an extra (its path neighbor $p_e$ has level $e$), distinct from $x,v$. The reserved $x,v,q$ have deficiencies $1,1,2$. None is a nonselected level-$(e-1)$ neighbor, and $D\ge4+(k-3)/2=(k+5)/2$.

If $x$ has level $e-2$, a predecessor $q$ of $x$ at level $e-3$ is an extra distinct from $v$; the reserved deficiencies are $2,1,3$, giving the stronger $(k+9)/2$.

\proofsubcase{Neither selected extra attaches to the endpoint.} Finally, suppose neither selected extra attaches to $p_e$. Then $u=p_{e-1}$ is selected. The extra neighbor $z$ of $p_e$ must be supported by a selected extra, say $x$, whose attachment index is $e-2$ or $e-3$ by the same girth/shortestness argument.

Index $e-2$ repeats coverage by $u$, so $x$ attaches to $p_{e-3}$. The selected vertex $u$ cannot be dominated by $p_{e-2}$, as that would repeat the coverage of $p_{e-3}$ by $x$. Thus $v$ attaches to $u$.

The final four path positions are covered by $u,x,v$ and the prefix pairs end at $p_{e-5}$, giving $e\equiv3\pmod4$.

The levels of $x,z$ are exactly $e-2,e-1$, since $p_e$ is reached by the two-edge path from $x$. The level of $v$ is $e-2$ or $e-1$. The high supports are $u$ and possibly $v$, which are adjacent.

Any far unselected extra must have a nonselected extra neighbor at level $e-1$: a second path neighbor is impossible for a path-supported extra, and for a $v$-supported extra it would make a triangle or four-cycle with $u,p_e$. A second selected neighbor is impossible because high supports are adjacent.

The level-$(e-1)$ neighbor must be supported by $x$ or (if it is low) $v$; no earlier support is high enough. If $v$ is high then $x$ is adjacent to $v$, so the far extra must be supported by $u$. If $v$ is low then $u$ is already the only high support.

Thus the neighbors are distinct, by absence of four-cycles.

The extra $z$ adjacent to $p_e$ cannot be such a neighbor: a far extra supported by $u$ would form a four-cycle with $z,p_e,u$.

The reserved $x,v,z$ contribute at least $2+1+1=4$ to $D$. All remaining far extras pair injectively with remaining nonfar extras, yielding $D\ge4+(k-3)/2=(k+5)/2$. This completes all cases.
\end{proof}

\section{Proof of the exact upper bounds}\label{sec:upper}
Let $G$ maximize the gap at an order in Theorem~\ref{thm:main}. The witnesses imply $L\le B_n$. Lemma~\ref{lem:slack} makes $s=1$ and supplies the hypotheses of Lemma~\ref{lem:class}; $e$ is odd and $k$ has the same parity as $n$.

For $n\ge78$ the slack-one estimates give $k\ge2n/5-1$. For the finite interval the exact parameter tests verify $d_{\max}\le3$, $k-1>d_{\max}$, $k/2>d_{\max}$, and $(k+5)/2>d_{\max}$ at even orders, and $k-1>d_{\max}$ at odd orders.

If $n$ is even, the constructed loss is at most $1+3/(n-1)$, so \eqref{eq:loss} gives $D\le3$. Alternatives 1, 2, and 4 in Lemma~\ref{lem:class} exceed this for $n\ge78$ by the bound on $k$, and the finite tests give the same exclusions for smaller even orders.

Hence $e\equiv3\pmod4$ and $D\ge1$. Minimizing the loss in \eqref{eq:loss} over this progression gives the even formula of Theorem~\ref{thm:main}.

If $n$ is odd, the even-$k$ alternatives 2 and 3 are impossible. Moreover $D\le(n-1)/4+5$, which is smaller than $k-1$ for $n\ge78$; the finite tests establish $D\le d_{\max}<k-1$ otherwise.

Thus alternative 4 holds. Substitution in \eqref{eq:loss} gives the odd loss at least $5/4+[17/8+(e-(n+1)/2)^2/2]/(n-1)$. Minimizing over $e\equiv3\pmod4$ gives the odd formula. Together with the constructions this proves Theorem~\ref{thm:main}. As none of the upper-bound arguments required an existing cycle, admitting trees would not improve the maximum.\hfill$\square$

\section{Computational checks and formal verification}
\paragraph{What is proved, and what is tested.} The proof is combinatorial for $n\ge78$; the remaining stated finite range is proved by the exact arithmetic parameter tests in Lemma~\ref{lem:slack}. It does not depend on heuristic graph search or numerical solver output.

The supplementary code provides reproducible computational checks. An exact labelled generator extends a graph by a new vertex with a neighbor set having pairwise distance at least three in the previous graph (or in distinct components). This enumerates every triangle- and four-cycle-free labelled graph exactly once in fixed label order, including disconnected intermediates.

Connected graphs of orders 2 through 8 were checked by breadth-first search and subset enumeration for total domination. The total is 721,344 connected graphs. Of these, 72,180 satisfied a related small-order low-deficit screen with $e\ge3$ and passed a relaxed numerical test (in the even-$k$ branch, $2D\ge k-2$ rather than $2D\ge k$).

None meets the full hypotheses of Lemma~\ref{lem:class}: for $n\le8$ and $e\ge7$, the geodesic occupies all vertices and its terminal vertex is a leaf. This enumeration is a small-order consistency check, not a direct exhaustive test of the structural lemma.

A separate SciPy/HiGHS mixed-integer program solved the total domination optimization for 120 explicit witnesses of orders 24 through 143. Each optimum was checked for feasibility and solver optimal status.

Thirty-two additional witnesses of orders 384 through 399 and 1024 through 1039 were directly checked using exact rational distances, short-cycle exclusion, a feasible total dominating set, and the forced-geodesic-pair lower certificate. Formula-only evaluations for all 19,617 orders from 384 through 20,000 checked the arithmetic and parameter choices.

A seeded stress suite of 250 random path-ear graphs contained two instances meeting the large-geodesic low-deficit screen. Another 96 targeted examples exercised the path-terminal-triple, two-selected-extra, and downgraded-level branches; all passed MILP and exact deficiency checks. These tests corroborate witness calculations and selected consequences of the structural analysis.

A separate GPT-6.3 Astra audit examined the proof line by line and searched 36 bounded parameter pairs ($e\in\{7,9,11,13\}$, $2\le k\le10$) for violations of the deficiency alternatives. The search reached 77,499 partial assignments at its edge-completion stage, not 77,499 distinct graphs, and found no violation; equality examples were recovered as positive controls. The audit identified no unresolved logical gap.

Exact symbolic checks confirm the loss identity, completed square, residue corrections and numerical threshold inequalities. These checks complement the mathematical proof. \par\paragraph{Formal certification.} The supplementary Lean development (Lean 4.19.0, standard library only) now formally proves both directions of Theorem~\ref{thm:main} for the entire stated range of orders. In \texttt{FullClassification.lean} every branch of Lemma~\ref{lem:class} is derived from actual graph adjacency, shortest walks, and total domination. The finite and large-order slack reductions are connected to the universal upper bound in \texttt{FullUpper.lean}.

The two witness families are defined as finite pendant theta graphs in \texttt{WitnessGraph.lean}; their connectedness, exclusion of triangles and four-cycles, existence of a five-cycle, unique minimum-degree vertex, exact distances, vertex counts, dominating sets and distance sums are proved in the subsequent witness modules.

The universal bound itself certifies that the displayed dominating sets are minimum. Finally, \texttt{SharpTheorem.lean} proves \texttt{sharp\_extremal\_theorem}, which combines the universal upper bound and attainment.

For clarity, the formal theorem is stated without rational division. Write $q=|A|$,
\[
Q=\sum_{a\in A}\sum_{v\in V(G)}d(a,v),
\]
and let $C_n=8(n-1)B_n$. Lean proves
\[
 q\big((n-2)^2+8(n-1)t\big)-8Q\ \ge\ q C_n
\]
for every graph in the stated class and order range, and equality for an actual graph of girth five at every such order. Since $q>0$ and $n>1$, division by $8q(n-1)$ gives precisely the claimed maximum formula. The factor $C_n$ is verified to equal the residue-dependent expression in the main theorem.

The archive contains 48 Lean modules and 323 printed axiom reports. The verified results use only ordinary Lean logical axioms and have no unfinished proof dependencies. This machine check establishes the mathematical statement in the supplied formal definitions; it is not human peer review or a priority guarantee.

\section{Implications and further questions}
The theorem gives a sharp, order-dependent lower bound on the number of selected vertices in an unweighted network satisfying its graph assumptions. It also shows why a distance-only estimate can be misleading: a distant core can grow while its total dominating set increases much more slowly. The result separates a genuine limitation of the statistic $b(G)$ from an artifact of finite graph search.

As every selected vertex also requires a selected neighbor, total domination models local coverage with mutual support. Related weighted total-domination problems have been studied in network information spreading~\cite{weighted}.

The attaining families also provide exact-optimum benchmark instances for evaluating total-domination solvers and graph-learning approaches that estimate graph invariants. These are mathematical implications and potential research uses; the present paper does not establish a performance improvement on deployed networks or extend its conclusion to arbitrary graphs, weights, or dynamics.

Further questions include further reducing the sufficient thresholds, resolving the remaining small-order cases, characterizing all extremizers, and examining higher girth.

\section*{Code availability, contributions and AI use}
\addcontentsline{toc}{section}{Code availability, contributions and AI use}
\paragraph{Code availability.}
The complete Lean source, verification scripts, and computational checks are publicly available at \url{https://github.com/TiwariDivyansh/total-domination-extremal-lean}. The exact verified version is \href{https://github.com/TiwariDivyansh/total-domination-extremal-lean/tree/bb35181632cb553554a3a9eaca8adb8d0dea90ea}{commit \texttt{bb35181632cb}}, distributed under the MIT license. The repository contains the build log, an axiom-audit script, and a SHA-256 manifest for file integrity.

\paragraph{Contributions and AI disclosure.}
Divyansh Tiwari initiated and directed the investigation, requested verification and participated in guided review of the problem, the central loss identity, the witness constructions and the strategy of the upper-bound proof.

Research exploration, mathematical arguments, computation, Lean formalization and manuscript drafting were conducted predominantly with OpenAI ChatGPT (GPT-6.2 and GPT-6.3 Astra, December 2026). A separate AI-model audit and symbolic checks are recorded in the research package.

This is independent research; no IIT Madras supervision or endorsement is claimed. Personal review of every proof detail and conventional journal authorship eligibility have not been established; human peer review has not occurred.

The complete stated theorem is machine-checked, including the threshold extension not covered by the earlier separate model audit. The prior disproof, amplification mechanism and theta construction are credited above. The inspected literature did not reveal a matching exact finite-order theorem, but this does not establish absolute priority.

\clearpage
\phantomsection

\end{document}